\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,62,85}
\usepackage[bookmarksnumbered,colorlinks,allcolors=ink,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Prescribing integral Tate defects over finite fields},pdfauthor={Dr Raj Kadiwar},pdfsubject={Preprint. Version 1, 3 January 2027.},pdfkeywords={integral Tate conjecture, descent of cycles, finite fields, unramified cohomology}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cN}{\mathcal N}
\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}

\newcommand{\SB}{\operatorname{SB}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\nr}{\mathrm{nr}}

\newcommand{\Div}{\mathrm{div}}
\newcommand{\one}{\mathbf 1}
\newcommand{\barV}{\overline V}
\newcommand{\barU}{\overline U}
\newcommand{\bark}{\overline k}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\W}{\mathrm W}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-24.31pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 3 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Prescribing integral Tate defects\\over finite fields\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}
Fix a finite field \(k\) and a finite abelian group \(A\). We construct a smooth projective geometrically integral variety with a \(k\)-point on which the entire numerical descent defect in codimension two over the extension of degree \(d\) is \(A/A[d]\). Its primary parts give the cokernels of both the fixed geometric and the arithmetic integral cycle maps, simultaneously at every prime, including the characteristic. We determine restriction and transfer, and exhibit a compatible finite summand of degree-three unramified cohomology realizing its quotient by the maximal divisible subgroup. The construction cuts a product of projective joins through prescribed subvarieties. A determinant on a Severi--Brauer scheme tests arbitrary cycles on the section. An auxiliary finite group isolates one prescribed cyclic factor per join. We account for the additional cohomological torsion at primes dividing its order.
\end{abstract}

\section{The realization problem}

A cycle class over an algebraic closure can be fixed by Frobenius even when no cycle over the ground field represents it. We ask which finite groups can measure this failure, with both the ground field and the behaviour over its extensions specified. We also ask whether the same construction controls classes in arithmetic cohomology, where the kernel of restriction to geometric cohomology presents a further difficulty.

Fix \(k=\F_q\) of characteristic \(p\), an algebraic closure \(\bark\), \(k_d=\F_{q^d}\subset\bark\) and \(G_d=\Gal(\bark/k_d)\). Write \(\sigma\) for arithmetic Frobenius over \(k\). In actions of finite groups of automorphisms we use inverse pullback for a left action. For a smooth projective geometrically integral \(V/k\) put \(V_d=V_{k_d}\) and \(\barV=V_{\bark}\). We use the same subscripts and bars for other varieties. Let \(N^i\) denote integral cycles modulo numerical equivalence. Our first group is
\[
 \Delta_d(V)=\coker\bigl(\CH^2(V_d)\longrightarrow N^2(\barV)^{G_d}\bigr).
\]
For a rational prime \(v\), let \(D_{v,d}\) and \(C_{v,d}\) be the cokernels of the cycle maps from \(\CH^2(V_d)\otimes\Z_v\) to \(T_{v,d}\) and \(B_{v,d}\), respectively, where
\begin{align}
 T_{v,d}(V)&=
 \begin{cases}
 H^4_{\et}(\barV,\Z_v(2))^{G_d},&v\ne p,\\
 H^4_{\crys}(V_d/\W(k_d))^{\Phi=p^2},&v=p,
 \end{cases} \label{targets}\\
 B_{v,d}(V)&=\varprojlim_s H^4_{\et}(V_d,\Z/v^s(2)).\label{arith}
\end{align}
Here \(\W\) denotes Witt vectors. In \eqref{targets}, \(\Phi\) is \emph{absolute semilinear} crystalline Frobenius, as in \cite[(1.1)--(1.2)]{SSJ}. In \eqref{arith} the coefficient complex is \(\mu_{v^s}^{\otimes 2}\) away from \(p\) and \(\nu_s(2)[-2]\) at \(p\), with \(\nu_s(a)=W_s\Omega^a_{\log}\) on the small \'etale site. We use the arithmetic map through integral \'etale motivic cohomology of weight two as in \cite[\S2]{CTK}. In particular, comparison of the two targets at \(p\) requires a check of cycle images. The geometric inverse-limit group for \eqref{arith} uses the same coefficients on \(\barV\). At \(p\) it will be compared with crystalline cohomology on these varieties through explicit bases.

Restriction uses pullback. Transfer uses proper pushforward of cycles, conjugate sums on fixed geometric groups, Witt trace on the crystalline target and finite \'etale trace on arithmetic coefficients. Crystalline trace commutes with absolute Frobenius. Indeed after the faithfully flat Witt extension it sums the relative Galois action, just as pullback of a pushed cycle sums the conjugate cycles. This verifies compatibility without division by the extension degree, even when \(p\) divides it. Section~\ref{unram} checks the usual field corestriction on unramified classes.

Let
\[
 \cH_d=H^3_{\nr}(V_d,\Q/\Z(2)),\qquad
 \cH_{v,d}=H^3_{\nr}(V_d,\Q_v/\Z_v(2)).
\]
We follow \cite[\S1.1]{CTK}. The latter group is the group of global sections of the Zariski sheaf associated to degree-three \'etale cohomology with the indicated direct-limit coefficients. We have \(\cH_d=\bigoplus_v\cH_{v,d}\). For an abelian group \(M\), let \(M_{\Div}\) be its maximal divisible subgroup and \(M[d]\) the kernel of multiplication by \(d\).

\begin{thm}\label{main}
For every finite field \(k\) and every finite abelian group \(A\) there is a smooth projective geometrically integral variety \(V/k\) with a \(k\)-point such that, for every \(d\ge1\) and every prime \(v\),
\begin{align}
 \Delta_d(V)&\simeq A/A[d],\label{numclaim}\\
 D_{v,d}(V)\ \simeq\ C_{v,d}(V)\ &\simeq\
 \cH_{v,d}/(\cH_{v,d})_{\Div}
 \ \simeq\ (A/A[d])\otimes\Z_v .\label{cohclaim}
\end{align}
For \(d\mid e\) the same identifications give restriction and transfer by
\[
   [a]_d\longmapsto [a]_e,\qquad
   [a]_e\longmapsto [(e/d)a]_d,
\]
respectively. There are compatible injections \(\iota_d:A/A[d]\to\cH_d\) such that
\[
    \cH_d=(\cH_d)_{\Div}\oplus\iota_d(A/A[d]).
\]
The displayed finite summands restrict to zero after adjoining \(k_N\), where \(N=\exp A\).
The projection from \(\CH^2(\barV)^{G_d}/\im\CH^2(V_d)\) to \(\Delta_d(V)\) has compatible sections.

The entire geometric degree-four cohomology is generated by algebraic classes over \(\Z_v\) for \(v\ne p\), including integral torsion, and over \(\W(\bark)\) in crystalline cohomology. For \(A\ne0\) one can take
\[
                       \dim V=2N(N-1)+10.
\]
\end{thm}

The dimension depends only on the exponent. The assertions concern the whole cycle cokernels. We leave the divisible group in the theorem and the kernel of the projection from Chow descent undetermined. The varieties constructed here are general smooth projective varieties. Elliptic curves serve as auxiliary inputs.

\begin{ex}
Take \(A=\Z/4\oplus\Z/2\) over \(\F_2\). A single variety of dimension \(34\) gives the entire group at odd levels, a cyclic group of order two at levels congruent to two modulo four, and zero at all other levels. The maps for \(1\mid2\) project onto the first cyclic factor modulo two and send its generator back to the element \((2,0)\). The arithmetic calculation in this example uses logarithmic coefficients at the very prime where the defect occurs.
\end{ex}

\subsection*{Previous work and the proof strategy}

Pirutka \cite[Theorem 3.7]{Pir} constructed failures of descent for codimension-two Chow classes on geometrically rational fivefolds. See also P\'al \cite[Theorems 1.2--1.3 and Corollary 1.4]{Pal} for related statements at two. These statements are not inputs here. Scavia and Suzuki \cite[Proposition 6.2 and Examples 6.4--6.5]{SSC} explain the connection with torsion in integral cycle cokernels. Their constructions in \cite[Theorems 1.4--1.5]{SSG} exhibit nonalgebraic arithmetic classes restricting to zero geometrically. In our construction, arithmetic degree four maps isomorphically to the invariants of the geometric coefficient group. The geometric triviality of our finite unramified summands occurs in degree three. The comparison of the reduced unramified group with the torsion in the arithmetic cokernel is due to Colliot-Th\'el\`ene and Kahn \cite[Theorem 2.2]{CTK}.

Other counterexamples concern the union of open-subgroup invariants in geometric cohomology modulo torsion, with cycles over the algebraic closure. Pirutka and Yagita \cite[Theorem 1.1]{PY} treat \(2,3,5\), and Kameko \cite[Theorem 1.1]{Kam} treats every prime, allowing the finite field of different characteristic to vary. That geometric map is surjective here. Extension behaviour also has precedents. Scavia and Suzuki \cite[Theorem 1.6]{SSU} obtain examples over suitable finite fields of odd characteristic with full \(2\)-primary degree-three unramified group of order two over every finite extension. In Theorem~\ref{main} the reduced groups vanish over every extension containing \(k_N\).

The two-factor lattice quotient has a precedent in the Chow theory of classifying spaces. For the norm-one torus of \(k_n/k\) the character lattice is \(L'=R'/\Z\one\), where \(R'=\Z[C_n]\) and \(\one\) is the sum of the permutation basis. For two such factors, the restriction image in codimension two over \(k_d\) follows from the decomposable subgroup of Blinstein and Merkurjev \cite[Lemma 4.2 and Appendix A-II]{BM}. For a quadratic extension compare also \cite[Lemma 7.1]{KM}. Indeed let \(H=\langle\sigma^d\rangle\) act on these labels. A character fixed by any subgroup lifts to one fixed by that subgroup, since its first cohomology with coefficients in \(\Z\) vanishes. Thus the products and quadratic traces describing the image lift to invariants in \(\Sym^2(R'\oplus R')\). Conversely its orbit sums come from transfers of products at the stabilizer. When the stabilizer exchanges the two factors of a monomial, use the second Chern class of the induced pair of lines.

On each pure summand, multiplication by the primitive linear form \(\one\) identifies the kernel of \(\Sym^2 R'\to\Sym^2 L'\) with \(R'\), whose first \(H\)-cohomology vanishes. In the mixed summand all orbits of pairs are free. Thus the image there is exactly the norm image in \(L'\otimes L'\). Cyclic difference identifies \(L'\) with the augmentation ideal. Lemma~\ref{rows} below gives the cyclic cokernel of order \(n/\gcd(n,d)\). Its level-one generator restricts to a generator at each level, so restriction and transfer here also follow by reduction and the norm identity.

For the localization calculation see Sala \cite{Sala}. The displayed cokernel in Proposition 3.6 of version 1 and Proposition 4.6 of the journal edition uses \(I\), while the preceding exact sequence uses \(J\), the ideal in the split symmetric algebra. We use the direct calculation below. The extra issue is that a projective section may have cycles beyond those coming from the ambient open. The determinant test must control \emph{all} of them.

We use projective approximations in the spirit of \cite{Ek,ABM}. A resolution of a join lets us compare low-degree cohomology before and after taking sections, including Hodge cohomology in small characteristic. On each section we place a threefold with prescribed curve degrees together with a twisted projective fibration of exact geometric period. These give a divisibility condition on the restriction of the structure sheaf of every cycle. To prescribe several cyclic factors without spurious mixed terms, we take a quotient by a group acting regularly on unordered pairs of labels. The final part of the proof analyzes primes dividing the order of that group. Treating only primes dividing \(A\) would leave the whole-group assertion open.

We assume \(A\ne0\) until the last section. Fix a decomposition
\begin{equation}\label{decomp}
 A=\bigoplus_{j=1}^m\Z/n_j,\qquad n_j\ge2,\qquad N=\operatorname{lcm}_j n_j.
\end{equation}
Choices of generators and of cyclic positions will be made once over \(k\).

\section{Projective joins and low-degree cohomology}\label{cutsec}

\subsection{The labelled open and a resolution}

Let \(n\ge2\), let \(E\) be a finite set with at least two elements, and let \(R\) be a large integer. We use projective bundles of lines. Embed
\[
 B_n=\Res_{k_n/k}\PP^{R-1}
\]
by the Segre embedding of its conjugate factors, descending the tensor product of the hyperplane bundles and the space of sections. In independent coordinate spaces take the projective join of one copy for each \(a\in E\). A point of the join is represented by a list of tensors, each either zero or decomposable, modulo common scaling. We call the copies indexed by \(E\) the ends. On the open where every tensor is nonzero we have a point of each \(B_n\), and their tautological Segre lines are identified with one common line. This open is smooth. It is a torus bundle over the product of the ends.

Write \(Q\) for a nonempty finite product of such joins and \(Q^\circ\) for the product of the opens. The lists \(E,n\) may vary among the factors. On a geometric block use \(x_{a,i}\) for the hyperplanes of the individual positions \(i\in\Z/n\), with \(\sigma x_{a,i}=x_{a,i+1}\). Line bundles will be written additively. The sums \(\sum_i x_{a,i}\) agree for all ends of this block. Their common value \(h\) is its ambient hyperplane. Put
\[
 P_n=\Z[\Z/n],\quad I_n=\ker(P_n\xrightarrow{\epsilon}\Z),
 \qquad W_E=\ker(\Z[E]\xrightarrow{\epsilon}\Z),
\]
where \(\epsilon\) is augmentation, and put \(\one=\sum_i e_i\) in the basis of \(P_n\). The lattice of labels of this block is
\begin{equation}\label{label}
 L(E,n)=\big(\Z[E]\otimes P_n\big)/(W_E\otimes\Z\one).
\end{equation}
Write \(L\) for their direct sum.

To see that these are exactly the geometric Picard groups of the opens, construct a projective model \(\widetilde Q\to\bar Q\) over \(\bark\). In every end remember the first \(n-1\) positions. Over the product of the remembered projective spaces let \(\mathcal L_a\) be the tensor product of their tautological lines in end \(a\). For this block take the projective bundle of lines in
\[
                    \bigoplus_{a\in E}\mathcal L_a\otimes\bark^R .
\]
Take the product of these bundles over all blocks. The resulting morphism, given by the tensors, is an isomorphism over \(\bar Q^\circ\). On a stratum with \(c\) missing ends in total the fibre has dimension
\[
 h'=\sum_{\text{missing ends}}(n-1)(R-1).
\]
Each missing end costs \(n(R-1)+1\) dimensions downstairs, so the stratum has codimension \(h'+cR\), and its preimage has codimension \(cR\). Hence for \(R\ge2\) removing the boundary does not change the geometric Picard group upstairs. The relative hyperplane \(h\) and the \(x_{a,i}\) for \(0\le i<n-1\) form a basis in each block. On the open the omitted label is \(h-\sum_{i<n-1}x_{a,i}\). This proves \eqref{label} with its natural action. We do not require an equivariant choice of omitted positions.

For \(R\ge3\) the geometric cohomology of \(\widetilde Q\) in degrees one to four is, in order,
\begin{equation}\label{low}
                  0,\qquad L,\qquad 0,\qquad \Sym^2 L,
\end{equation}
with scalar extension and Tate normalization understood. This holds for integral \'etale cohomology at invertible primes and crystalline cohomology over \(\W(\bark)\). The Hodge groups \(H^i(\Omega^j)\) in this range vanish for \(i\ne j\), and the diagonal groups have the same monomial bases over \(\bark\). These are the projective bundle formulas. For the Hodge assertion one can filter forms by the number pulled back from the base. The relative cohomology of the \(a\)-forms on projective space is concentrated in degree \(a\), generated there by the \(a\)-th power of the hyperplane class. The same powers of the relative hyperplane on the total space lift these generators, giving the direct sum formula. The description by first Chern classes is valid in arbitrary characteristic.

\subsection{The finite quotient and the cutting lemma}

Allow a finite constant group \(\Gamma\), of order prime to \(p\), permuting the ends in each block by permutations of the corresponding tensor spaces. This includes the trivial group. Let \(Q^f\subset Q^\circ\) be the locus of free action. We assume that the action on the sets of ends jointly is faithful. A point fixed by a nonidentity element has two coincident Segre points in some block, a condition of codimension at least \(n(R-1)\) on that open.

The quotient \(Q/\Gamma\) is projective and the quotient map is finite. Indeed take a projective linearization from the Segre embedding of the product, with homogeneous coordinate ring \(S\). Each homogeneous generator is integral over \(S^\Gamma\) by its orbit polynomial. Thus \(S\) is finite over \(S^\Gamma\), which is finitely generated over \(k\) by Artin--Tate. A sufficiently divisible Veronese subring gives projectivity of its Proj. Nonvanishing opens of homogeneous invariants of positive degree cover \(Q\). On a closed orbit first choose a section of sufficiently high degree nonzero everywhere on the orbit, by interpolation on the finite subscheme, then multiply its translates. On these opens degree-zero localization gives the affine quotients, as taking invariants commutes with localization in an invariant and taking the degree-zero part. This gives the finite map to \(\operatorname{Proj} S^\Gamma\) and separates different geometric orbits. Over \(Q^f/\Gamma\) the map is a finite \'etale torsor by the free-action criterion \cite[Tag 07S5]{Stacks}, so that open is smooth.

\begin{lem}[Cutting through prescribed subvarieties]\label{cut}
Fix \(b\ge3\) and \(R>b+1\). Let \(J\) be a \(\Gamma\)-stable smooth closed \(k\)-subscheme of the \emph{projective} \(Q\), contained in \(Q^f\), whose components have dimensions at most \(b/2\). We allow \(J=\varnothing\). There is a smooth projective geometrically integral \(b\)-fold \(V\subset Q^f/\Gamma\) containing \(J/\Gamma\). Its inverse image \(U\) is geometrically integral. Restriction from \(\widetilde Q\) to \(\barU\) is an isomorphism in degrees \(<b\) in geometric integral \'etale cohomology at every invertible prime, integral crystalline cohomology, de Rham cohomology and Hodge cohomology graded by total degree. In the range of \eqref{low} below \(b\), the description on \(\barU\) is equivariant for the end permutations by \(\Gamma\) and for the Frobenius action on positions. No stability of the section under arbitrary additional permutations is required.
\end{lem}

\begin{proof}
Fix a projective embedding of the quotient. Cut successively by hypersurfaces of sufficiently high degrees through \(J/\Gamma\). At every step work on the smooth open of the previous section in \(Q^f/\Gamma\), of current dimension \(a>b\). The prescribed quotient is closed in the projective quotient by finiteness, and is smooth by \'etale descent. On each component of the prescribed smooth subscheme of dimension \(c\) the embedding dimension is \(c\), and \(2c\le b<a\). Thus the positive-density assertion of Wutz \cite[Theorem 1.1(1)]{Wutz} permits a smooth next intersection on this open. It also permits nonvanishing on a finite reduced subscheme outside the open and disjoint from the prescription. More precisely the strata of embedding dimension \(c\) in the prescription have dimension at most \(c\), even with an extra isolated point. For the finite reduced set \(Y\) of boundary conditions, take the sections whose restriction is nonzero at every point. This single condition in the same theorem has relative size \(\prod_{y\in Y}(1-q^{-\deg y})>0\).

Use the images of the missing-end strata and the nonfree locus in the all-nonzero open, refining into finitely many locally closed strata if needed. At each step impose nonvanishing at a closed geometric point on each geometric component of each remaining boundary stratum, including all conjugates. This drops the dimension of every such component by at least one and removes isolated points. The quotient is finite, so all the dimension bounds remain valid downstairs. The final section misses the boundary. Additional lower bounds on degrees used below are allowed by the same positive density.

Let \(R_a\) be the scheme-theoretic inverse image in \(\widetilde Q\) at the stage of expected dimension \(a\), starting with \(\widetilde Q\) itself. A stratum of the indicated missing-end type has remaining dimension at most \(a-h'-cR\) downstairs and at most \(a-cR\) upstairs. A finite orbit only replaces a fibre by a finite union. The nonfree stratum in the original smooth open has zero-dimensional fibres and codimension greater than \(b\). Thus no boundary component can have dimension \(a\) or larger. Every component of \(R_a\) has dimension at least \(a\) by the number of equations, and the open part is smooth of dimension \(a\). The intersections are nonempty by the projective dimension theorem. The successive cuts have the expected codimensions everywhere on their intersection. They are local complete intersections in the smooth ambient scheme, so the intermediate schemes are Gorenstein and each new equation is a non-zero-divisor. We have made no smoothness assertion on their boundary. If \(h_a\) is the largest fibre dimension present for \(R_a\to\bar Q/\Gamma\), then
\begin{equation}\label{bound}
            a-h_a\ \ge\ \min(a,R)\ \ge\ b+1\qquad(a>b).
\end{equation}
At the last stage \(R_b=\barU\).

\smallskip\noindent\emph{\'Etale comparison.}
Fix \(\Lambda=\F_\ell\) with \(\ell\ne p\) and work over \(\bark\). For a constructible complex \(K\) use the bound
\[
          \delta(K)=\max_i\{\dim\operatorname{Supp}\mathcal H^i(K)+i\},
\]
where the dimension is that of the closure and zero sheaves are omitted. By Artin's affine theorem \cite[Expos\'e XIV, Theorem 3.1(d)]{SGA}, an affine direct image \(Rf_*\) does not increase \(\delta\). Indeed a torsion sheaf supported in dimension \(c'\) has \(R^j f_*\) supported in dimension at most \(c'-j\), and one applies the resulting bound to the cohomology sheaves. A proper direct image with fibre dimensions at most \(h\) increases \(\delta\) by at most \(h\). For a sheaf supported in dimension \(c'\), the support of \(R^j f_*\) has dimension at most \(c'-\lceil j/2\rceil\), by proper base change, the cohomological dimension bound on the fibres of the closed support, and the fibre dimension theorem. Also \(j\le2h\). The spectral sequence gives the claimed bound.

The Verdier dual of the constant sheaf on \(R_a\) has bound at most \(-a\). This holds initially by smoothness. For a cut \(i\) with complementary immersion \(j\), the dual localization triangle is
\[
     i_*D_{\rm cut}\Lambda\longrightarrow D_{\rm old}\Lambda
                  \longrightarrow Rj_*D_{\rm open}\Lambda .
\]
The complement of an effective Cartier divisor is affine over the ambient scheme, as is seen locally where it is principal. Thus the bound increases by at most one, as asserted. The open \(R_a\setminus R_{a-1}\) is proper over the affine complement of the hypersurface in the projective quotient. The proper and affine bounds applied successively, followed by duality, give
\[
        H^i_c(R_a\setminus R_{a-1},\Lambda)=0\qquad (i<a-h_a).
\]
Restriction is an isomorphism below \(a-h_a-1\) and injective at that endpoint. By \eqref{bound} the composite comparison is an isomorphism below \(b\) and injective at \(b\). In degree zero this proves geometric connectedness. Since the final smooth section upstairs is nonempty, it is geometrically integral, and the same follows for its quotient.

\smallskip\noindent\emph{Hodge and de Rham comparisons.}
Write \(\OO(u)\) for the pullback of a twist on the quotient. For any fixed vector bundle \(F_0\) on \(R_a\),
\begin{equation}\label{neg}
       H^i(R_a,F_0(-u))=0\qquad (i<a-h_a,\ u\gg0).
\end{equation}
Indeed by duality the groups in question are dual to the groups in degree \(a-i\) of \(F_0^\vee\otimes\omega_{R_a}(u)\). The higher direct images of the untwisted bundle vanish in degrees above \(h_a\) by the proper fibre dimension bound. Serre vanishing applies to their positive twists downstairs.

For the equations already imposed let \(E_a\) be the sum of their inverse line bundles on \(R_a\). Use the complex \(K_j(a)\) with term in degree \(-s\)
\[
           \Gamma^s E_a\otimes\Omega^{j-s}_{\widetilde Q}|_{R_a},
           \qquad 0\le s\le j,
\]
where \(\Gamma^s\) denotes divided powers. The differential takes out one conormal factor by divided-power comultiplication and wedges its differential. Locally, for equations \(f_i\) and a divided monomial \(\gamma_{\mathbf a}\) on the corresponding labels, this reads
\[
 \gamma_{\mathbf a}\otimes\omega\longmapsto
 \sum_{a_i>0}\gamma_{\mathbf a-\mathbf e_i}\otimes(df_i\wedge\omega).
\]
There is no factor \(a_i\). The equations are fixed sections of line bundles. Sending the corresponding dual frames of \(E_a\) to \(df_i\) gives a map to \(\Omega^1_{\widetilde Q}|_{R_a}\), since \(d(vf_i)=v\,df_i\) on \(R_a\) for any local unit \(v\). Thus the differential glues even for a singular intermediate cut. Repeated wedges vanish and opposite orders cancel, including in characteristic two. Initially this is \(\Omega^j_{\widetilde Q}\). At the final smooth section it resolves \(\Omega^j_{\barU}\). Indeed the conormal sequence there is locally split. Splitting off one conormal line at a time, the two terms involving a fixed positive total degree in that line map isomorphically by the divided-power rule. This works in small characteristic as well.

Choose the next degree \(u\) large enough in \eqref{neg} for the terms of all \(K_j(a)\), \(0\le j\le b\). Then \(R\Gamma(K_j(a)(-tu))\) has no cohomology below \(a-h_a-j\) for \(t\ge1\). Restriction to \(R_{a-1}\) costs one degree in the lower bound for the comparison cone. Filter the new complex by allowing at most \(s\) copies of the new conormal line. The differential preserves this increasing filtration. Its zero part is the restricted old complex, and the other graded pieces are
\[
          K_{j-s}(a)|_{R_{a-1}}(-su)[s],\qquad 1\le s\le j .
\]
The two twists \(-su\) and \(-(s+1)u\) before restriction give the bound \(a-h_a-(j-s)-1-s\) for their derived global sections. It follows that the composite restriction cone in form degree \(j\) is concentrated in degrees at least \(b-j\). The maps at the smooth endpoints are ordinary restriction of forms by construction. Filtering the de Rham complexes by form degree gives a comparison cone in degrees at least \(b\). For \(j>b\) the trivial shifted cone bound \(j-1\) suffices. No degeneration of a spectral sequence on intermediate sections is required.

\smallskip\noindent\emph{Integral coefficients.}
Take the restriction cone \(K\) over \(\Z_\ell\) or \(\W(\bark)\). It has finitely generated cohomology and its derived reduction gives respectively the mod-\(\ell\) or the de Rham comparison. On the crystalline side use derived base change at the nilpotent Witt bases \(W_s(\bark)\), including reduction to \(\bark\), and the smooth crystalline Poincar\'e lemma. The compatible perfect complexes pass by derived inverse limit to the complete Witt base with these same reductions \cite[Tags 07MU, 07MX, 07MY]{Stacks}. For a uniformizer \(v\) and residue field \(\kappa\) the exact sequence
\[
  0\longrightarrow H^i(K)/v\longrightarrow H^i(K\otimes^{\mathbf L}\kappa)
                  \longrightarrow H^{i+1}(K)[v]\longrightarrow0
\]
now gives \(H^i(K)=0\) for \(i<b\) by Nakayama. The endpoint injection established above ensures the reduction vanishes also in degree \(b-1\). Finally, the divisor labels on the section come from the actual open, so their action is the indicated one regardless of the choices in the resolution.
\end{proof}

\section{Two varieties for testing cycles}\label{markers}

We construct two auxiliary varieties for each integer \(n=n_j\). The first supplies an integral family of degrees on divisors. The second forces a divisibility condition on these degrees. The only need to enlarge the ground field in this construction is for the second variety. A common extension of degree prime to \(N\) suffices.

\subsection{A threefold with prescribed degrees}

\begin{lem}\label{testcurve}
There is a smooth projective geometrically integral threefold \(S/k\) with a \(k\)-point and an equivariant homomorphism
\[
    M=P_n\oplus I_n\longrightarrow\Pic(\bar S)
\]
inducing an isomorphism \(M\simeq N^1(\bar S)\). Degrees on finitely many maps \(\PP^1_{\bark}\to\bar S\) generate \(M^\vee=\operatorname{Hom}(M,\Z)\). The elements \(e_{i+1}-e_i\) of the second summand are represented by a cyclic list \(D'_i\) of line bundles over \(k_n\) whose total tensor product is trivial.
\end{lem}

\begin{proof}
Use a two-end join with labels \(x_i,y_i\), and trivial \(\Gamma\). In \eqref{label} the \(x_i\) give \(P_n\) and \(y_i-x_i\) corresponds to \(e_{i+1}-e_i\). Indeed cyclic difference on \(P_n\) has image \(I_n\) and kernel \(\Z\one\). The relation \(\sum_i(y_i-x_i)=0\) comes with a trivialization from the joined lines.

An element of the dual lattice is an integral list of degrees on the \(x_i,y_i\) with the two sums equal. Choose a finite generating set of lists with all entries positive. One may add large multiples of the all-ones list and include that list. Over \(k_n\) take one copy of \(\PP^1\) per list. Map to each position by a Veronese map of the specified degree followed by a linear inclusion. Choose \(R\) sufficiently large. The two Segre lines on each curve have the same degree, so an isomorphism over \(k_n\) places the curve off both ends. Projecting to any position verifies it is a closed immersion in the open, and properness gives a closed immersion in the projective join.

Use disjoint coordinate subspaces for the curves and their field conjugates, even when lists agree. More explicitly, choose the coordinate space with basis blocks indexed by the lists and a copy of \(\Z/n\) recording a field conjugate. Use equal block sizes large enough for all the degrees, padding with zero coordinates. Choose the initial Veronese coordinates over \(k_n\), so their transports return after \(n\) steps. Frobenius permutes the blocks together with the position labels. This choice is available by descent of finite-dimensional vector spaces. Equivalently one may take disjoint blocks in each position for the original lists and each possible source position, and transport by conjugation. Include a \(k\)-point on unused coordinates. The union is a smooth closed subscheme over \(k\). Apply Lemma~\ref{cut} with \(b=3\).

The labelled bundles on the resulting \(S\) have the indicated degree functionals. They generate the entire numerical divisor group. Indeed every divisor gives integer evaluations on the curves. Express the dual basis as integral combinations of these evaluations and take the corresponding integral coordinates. They are the cohomological coordinates by the degree-two isomorphism of Lemma~\ref{cut} at any one invertible prime, since the degree pairings are the prescribed ones. Subtracting the resulting labelled divisor leaves cohomology class zero and hence numerical class zero. The dual evaluations show independence.
\end{proof}

\subsection{A fibration with a prescribed geometric period}

\begin{lem}\label{period}
For some \(K=k_e\) with \((e,N)=1\), chosen simultaneously for the finite list \eqref{decomp}, there is a smooth projective geometrically integral surface \(P/K\) with a \(K\)-point \(z\) and an Azumaya algebra \(\cA\) of degree \(n\) whose class over \(\bark(P)\) has order \(n\). Write \(T=\SB(\cA)\to P\). Every line bundle on \(\bar T\) has degree divisible by \(n\) on the projective-space fibres.
\end{lem}

\begin{proof}
Choose \(e\) arbitrarily large and prime to \(N\). With \(Q_0=\#K\), consider traces \(t\) satisfying
\[
       t\equiv Q_0+1\pmod{N^2},\qquad
       |t|<2\sqrt{Q_0},\qquad p\nmid t .
\]
The number of such integers tends to infinity. If \(p\mid N\) the congruence already implies the last condition. Otherwise we exclude one residue class of the progression modulo \(p\). By Waterhouse \cite[Theorem 4.1]{Water} each gives an ordinary elliptic curve over \(K\). At most six traces occur in one geometric isogeny class. Indeed an isogeny over a finite extension implies equality of suitable powers of Frobenius roots after choosing conjugates. For ordinary roots these powers remain nonreal, since the two slopes differ. Thus the quadratic fields agree and the oriented roots differ by a root of unity in this imaginary quadratic field. There are at most six such roots of unity.

Choose geometrically nonisogenous curves \(E_0,D\) from the list. Each group of rational points has order divisible by \(N^2\) and is generated by at most two elements, so its exponent is divisible by \(N\). For the first curve take the Lang isogeny \(\operatorname{Frob}_{Q_0}-1\), which has constant \'etale kernel \(E_0(K)\). Quotient the source by the kernel of a surjection \(E_0(K)\twoheadrightarrow\Z/n\) to get a cyclic \'etale isogeny \(E'\to E_0\) of degree \(n\). On \(D\) take a divisor \(D_0\) representing a rational degree-zero class of exact order \(n\), with \(\operatorname{div}(u)=nD_0\). One can use the difference of a point of order \(n\) and the origin.

Set \(P=E_0\times D\), with \(z\) its origin. Form the cyclic crossed product for \(E'\times D\to P\) and the line bundle \(\OO(D_0)\) with its \(n\)-th power trivialized by \(u\). In local frames this is the algebra with coefficient algebra the finite \'etale cover, a variable acting on it by a generator \(\gamma\), and \(n\)-th power the unit given by the power trivialization in that frame. A frame change scales the variable accordingly. After splitting the cover it is locally a matrix algebra, using diagonal idempotents and the cyclic shift with that unit on the wraparound. This gives the required Azumaya algebra with generic class \((E'/E_0,u)\), up to the harmless choice of generator or inverse.

Suppose a power \(h\) of the geometric generic class is zero. By the cyclic norm criterion \cite[Corollary 4.7.5]{GS}, \(u^h\) is the norm of a function \(w\) on \(\bar E'\times\bar D\). The divisor
\[
                    \operatorname{div}(w)-hD_0
\]
has orbit sum zero upstairs, where pullback from \(D\) is implicit. On each permutation orbit of prime divisors the norm kernel is the image of \(1-\gamma\), by taking successive partial sums of the coefficients. The divisor is therefore \((1-\gamma)J_0\) for an integral divisor \(J_0\). The Picard group of \(\bar E'\times\bar D\) is the direct sum of the two factor groups. Indeed after normalizing on the axes, a line bundle gives a pointed morphism \(\bar E'\to\Pic^0(\bar D)\), hence a homomorphism, necessarily zero by nonisogeny. Projecting to the second group gives \(h[D_0]=0\), so \(n\mid h\). The \(n\)-th power is zero since \(u^n\) is a norm. The norm criterion uses a separable cyclic extension and remains valid for \(p\mid n\).

The obstruction to descent of a hyperplane on the generic Severi--Brauer variety is the Brauer class up to sign. This follows directly by lifting the projective changes of coordinates to linear ones and taking their scalar two-cocycle, or from \cite[\S5.4]{GS}. Its period therefore divides the degree of any line bundle on the geometric generic projective fibre. The degree is locally constant on the connected base after \'etale local trivialization, giving the assertion on every fibre.
\end{proof}

Take \(K_n=Kk_n\), of degree \(n\) over \(K\). The relative restriction of scalars
\[
             X=\Res_{P_{K_n}/P}T_{K_n}
\]
is a smooth projective geometrically integral \(K\)-variety of dimension \(2+n(n-1)\). Over \(K_n\) it is the fibre product of \(n\) copies of \(T\) over \(P\). The external product of conjugate relatively ample bundles supplies projective descent. The fibre of \(T\) at \(z\) splits since \(\Br(K)=0\). Thus the geometric fibre of \(X\) there is
\[
          F_z=(\PP^{n-1})^n .
\]
Choose position labels \(i\in\Z/n\) so that \(\sigma^e\) shifts by \(e\), and denote the fibre hyperplanes by \(h_i\). On \(X_{K_n}\) there are genuine lines \(D_i\) restricting to \(h_{i+1}-h_i\), equivariant with those labels. On simultaneous splitting charts take the indicated differences of hyperplanes. The common scalar action cancels, so the linearization descends under the projective linear changes of frame. Their sum is canonically trivial by cancellation. The same construction gives a line of difference between any two factors, also after one more copy of \(T\) is added. These facts will be used to control individual coefficients of a virtual bundle.

\section{A free section with one block per cyclic summand}\label{section}

\subsection{A group on the ends}

For each \(j\) choose a prime \(r_j\ge7\), \(r_j\equiv3\bmod 4\), and put \(s_j=(r_j-1)/2\). Require the odd integers \(r_js_j\) to be pairwise coprime and prime to \(pN\). This is possible successively by Dirichlet's theorem, choosing \(r_j\) congruent to \(-1\) modulo \(4pN\) times the product of the preceding orders. On the finite set \(E_j=\F_{r_j}\) take the constant group
\[
 \Gamma_j=\{x\mapsto ax+b\mid a\in(\F_{r_j}^{\times})^2,\ b\in\F_{r_j}\},
 \qquad \Gamma=\prod_j\Gamma_j .
\]
The finite sets are labels. No inclusion of their fields in \(k\) is required. Write \(W_j=W_{E_j}\) and \(\delta_x\) for the permutation basis vector at \(x\in E_j\).

\begin{lem}\label{edge}
The action of \(\Gamma_j\) on unordered pairs of distinct elements is regular. Orient such a pair \(x\to y\) if \(y-x\) is a square. For every integer \(t\ge1\),
\[
 \left(\bigwedge\nolimits^2 W_j\otimes\Z/t\right)^{\Gamma_j}
      =(\Z/t)\,\omega_j,\qquad
 \omega_j=\sum_{x\to y}\delta_x\wedge\delta_y ,
\]
where the displayed cyclic group has order \(t\). For each prime \(v\mid|\Gamma|\), a Sylow \(v\)-subgroup \(H\) is cyclic of odd order. Its orbits on each \(E_j\) are free or fixed.
\end{lem}

\begin{proof}
Exactly one orientation holds because \(-1\) is a nonsquare. There is a unique affine map as above between any two ordered pairs with the preferred orientation. Thus the chosen wedges form a regular permutation basis for \(\bigwedge^2\Z[E_j]\). Contraction with augmentation kills their sum since every vertex has \(s_j\) incoming and \(s_j\) outgoing edges. Its kernel is precisely \(\bigwedge^2 W_j\), also after tensoring with \(\Z/t\), by splitting off one vertex. This proves the assertion on invariants, including at two. A Sylow subgroup lies in a single factor by coprimality. It is either the translation group or is conjugate to a subgroup of the cyclic multiplier group. The latter acts freely away from its fixed vertex.
\end{proof}

\subsection{Embedding the marked varieties}

Use the product \(Q\) with blocks \((E_j,n_j)\), and set
\[
        b=2N(N-1)+10,\qquad L_j=L(E_j,n_j),\qquad L=\bigoplus_j L_j .
\]
There is a natural exact sequence
\begin{equation}\label{augmentation}
 0\longrightarrow W_j\otimes I_{n_j}\longrightarrow L_j
         \xrightarrow{\text{sum of ends}}P_{n_j}\longrightarrow0 .
\end{equation}
Indeed the kernel of summing the ends in \eqref{label} is \(W_j\otimes(P_{n_j}/\Z\one)\), and cyclic difference identifies the last quotient with \(I_{n_j}\). With reference end \(0\), the inclusion sends
\[
      (\delta_a-\delta_0)\otimes(e_{i+1}-e_i)
                \longmapsto x_{a,i}-x_{0,i}.
\]
End zero splits the sequence for Frobenius. Averaging all end inclusions splits it also for \(\Gamma_j\) whenever \(r_j\) is invertible.

For each \(j\) take \(S_j\) from Lemma~\ref{testcurve} and \(X_j\) from Lemma~\ref{period} and the construction following it, with \(n=n_j\). Embed
\[
                       X_j\times (S_j)_K
\]
in \(Q^\circ_K\). Choose two distinct nonzero ends in block \(j\) and a sufficiently ample line bundle \(H_0\) over \(K\) on this product. In position \(i\) put \(H_0+D_i\) at the first chosen end and \(H_0+D'_i\) at the second. Everywhere else put \(H_0\), also in all other blocks. All these lines can be made very ample. In each block the sums of their classes are equal over \(K\), by the compatible trivializations. Equivalently the descended Segre lines are isomorphic over \(K\), since equality can be tested after extension to \(\bark\) by Hilbert 90. Choose the isomorphisms to obtain the point of the join off its boundary.

Fix a target block of length \(n'\) and write \(Y_j=X_j\times(S_j)_K\) for a source mark. Put \(F=Kk_{n'}=k_{en'}\), since \(K=k_e\) and \((e,n')=1\). For each source end \(a\) in this block the line \(\mathcal L_{j,a,0}\) just specified at position zero is defined on \((Y_j)_F\). Choose a basis of its full space of sections \emph{over \(F\)}, before extending to a common splitting field. Base change of sections preserves that basis. Transport it semilinearly to the other positions and conjugates. With labels \(c\bmod e\) for the conjugate and \(i\bmod n'\) for the position, Frobenius sends \((c,i)\) to \((c+1,i+1)\). This is a single orbit. After \(e\) steps the source returns and the position shifts by \(e\), as required for \(D_i,D'_i\) in the active block. After \(en'\) steps the basis itself returns, because it was chosen over \(F\).

More explicitly, use the same coordinate space at every target end. At position zero over \(k_{n'}\), take
\[
 \bigoplus_{j,a}\Res_{F/k_{n'}}
    \bigl(H^0((Y_j)_F,\mathcal L_{j,a,0})^\vee\bigr)
       \ \oplus\ k_{n'}^{\,m'} .
\]
Here \(\Res\) means restriction of scalars of vector spaces. Over \(F\) the summand indexed by \((j,a)\) splits into the \(e\) conjugate spaces, by the separability of \(F/k_{n'}\). Use the identity summand for the complete linear system of the original mark. This gives the position-zero map over \(F\), hence the map over \(K\) to the corresponding end by Weil restriction. Transport the Segre identifications chosen over \(K\) as well. An end permutation moves each tensor by the identity between copies of the coordinate space, preserving its source labels \(j,a\). It therefore commutes with Frobenius. Choose \(m'\) in each block to give a common dimension \(R\) and leave at least one spare basis vector per end. Projection to any one geometric position recovers a closed immersion by very ampleness, so the map to the open is a closed immersion. Properness makes the image closed in \(Q_K\).

The images of distinct translates are disjoint, since at a moved end they use disjoint source blocks. The same holds for distinct marked varieties and their distinct field conjugates. Add the orbit of a \(k\)-point given by unused rational coordinate vectors, distinct for the ends within each block, and rational identifications of the Segre lines. The resulting union is smooth, closed in \(Q\), and lies in \(Q^f\). Its largest dimension is at most \(5+N(N-1)=b/2\). We may enlarge \(R\) further to meet Lemma~\ref{cut}. Apply that lemma to obtain \(U\) and
\begin{equation}\label{cover}
                         \pi:U\longrightarrow V=U/\Gamma .
\end{equation}
Both have a \(k\)-point. Each unordered pair of nonzero ends in a block occurs as the two active ends of a translate of the corresponding marked variety, by Lemma~\ref{edge}. Either ordering will suffice.

\subsection{The geometric integral lattice upstairs}

On \(\barU\), Lemma~\ref{cut} gives \eqref{low} and the diagonal Hodge groups through total degree four. In particular the classes of the labelled monomials give bases over every \(\Z_v\) for \(v\ne p\) and over \(\W(\bark)\) at \(p\). The monomial representatives are defined over \(k_N\). We claim that the integral geometric numerical lattice is exactly
\begin{equation}\label{numlattice}
                    N^2(\barU)=\Sym^2 L .
\end{equation}

Fix one prime different from \(p\). By hard Lefschetz and Poincar\'e duality in rational \'etale cohomology \cite[Th\'eor\`eme 4.1.1]{Weil}, the degree-four monomials pair nondegenerately with those same monomials multiplied by the \((b-4)\)-th power of an ample class. The intersection matrix has integer entries and nonzero determinant. For an arbitrary codimension-two cycle its intersections with these complementary classes therefore give unique rational coordinates. The same coordinates occur at all primes since all the bases are algebraic and the intersection numbers agree. For the degree comparison write the divisor factors as differences of very ample classes and intersect successively with general members over the infinite algebraic closure. This needs only compatibility with divisor products and degrees. There is no unimodularity assumption on the intersection matrix. At \(p\) we use the crystalline cycle class and its rational compatibility with products and degrees, via the logarithmic classes of Gros \cite[II \S4, III \S2, IV Proposition 3.1.1]{Gros}. In codimension two the leading Chern class formula on an integral subvariety \(Z\) is \([Z]=-c_2(\OO_Z)\), with coefficient one up to sign. Thus the class is integral before using the rational intersection pairing. A rational number lying in every \(\Z_v\) for \(v\ne p\) and in \(\W(\bark)\) at \(p\) is an integer. Finally numerical triviality is equivalent to the vanishing of these coordinates, using the intersection pairing in one rational realization. This proves \eqref{numlattice} equivariantly. The same argument in degree two identifies the divisor lattice with \(L\).

It follows that for every \(d,v\)
\begin{equation}\label{fixed}
               T_{v,d}(U)=\bigl(\Sym^2 L\bigr)^{G_d}\otimes\Z_v .
\end{equation}
For the crystalline assertion first pass to \(k_d k_N\). On the algebraic basis the absolute Frobenius scales the classes by \(p^2\) and acts by Witt Frobenius on the coefficients. The weight-two equation therefore requires all coefficients to belong to \(\Z_p\). Descent to \(k_d\) amounts to taking invariants on the labelled lattice by finite \'etale base change and faithful flatness. This argument uses the semilinear equation itself.

\section{The cyclic calculation on the cover}\label{cyclicsec}

Fix a field \(k_d\). A labelled integral divisor class fixed by the corresponding subgroup of Frobenius lifts to a line bundle over that field. Indeed the label maps into the geometric Picard group equivariantly and the Brauer group of a finite field is zero. For cycles over finite extensions, transfer means proper pushforward under change of constants. Its geometric value is the sum of the conjugate classes.

We first consider the following \emph{intersection} in \(\Sym^2 L\):
\[
 \mathcal B_d=\left(\bigoplus_j\Sym^2 L_j\right)^{G_d},
 \qquad
 \mathcal R_d=\mathcal B_d\cap
              \im\bigl(\CH^2(U_d)\longrightarrow N^2(\barU)\bigr).
\]
There are also mixed components between distinct blocks. Projecting a cycle onto a block need not preserve descent. We will remove the mixed components by actual cycles in Section~\ref{average}.

\subsection{Classes that descend directly}

Fix one block, write \(n=n_j\), \(g=\gcd(n,d)\), \(t=n/g\), and on its positions put \(\rho=\sigma^g\). The subgroup generated by \(\sigma^d\) on these labels equals \(C_t=\langle\rho\rangle\). Write \(\cN_t=1+\rho+\cdots+\rho^{t-1}\). The norms of tensors of labelled divisors are realized by transfer from the field \(k_d k_n\) of degree \(t\) over \(k_d\).

Split \eqref{augmentation} using the reference end. We obtain a permutation lattice \(P_n\) and one copy of \(I_n\) for each nonzero end. The invariant tensors involving a permutation factor descend. Namely, for an orbit of basis vectors choose its representative and the corresponding coefficient in the other lattice. The coefficient is fixed by the stabilizer. Realize the two divisors over the stabilizer field and transfer their product. In a symmetric square of a permutation lattice use unordered pairs with repetition. If the stabilizer exchanges two different entries, the product over its field is the second Chern class of the pushforward of one of the lines along the quadratic extension separating them. This follows by base change to the two conjugate lines. In all other cases take ordinary products over the stabilizer field, then transfer.

For the symmetric square of a single \(I_n\), decompose for \(C_t\) as
\[
                       I_n\simeq I_t\oplus\Z[C_t]^{g-1}.
\]
Use augmentation zero on the first orbit and match the other orbits to the first by equivariant bijections, taking differences. It suffices to treat \(\Sym^2 I_t\). Write \(z_i\) for a permutation basis of length \(t\) and put
\[
              Q_0=\sum_i z_i^2,\qquad
              Q_a=\sum_i z_i z_{i+a}\quad(1\le a\le t/2).
\]
The invariant basis on the full symmetric square comprises \(Q_0\), the \(Q_a\) with \(a<t/2\), and \(Q_{t/2}/2\) for even \(t\). The kernel of the derivation sending each \(z_i\) to \(1\) in degree two is \(\Sym^2 I_t\). To see this split off one basis vector of augmentation one and use torsion-freeness. The derivative of each full sum is \(2\sum_i z_i\), whereas that of the half sum is \(\sum_i z_i\). Thus the coefficient of the half sum is even in the kernel, which is generated on invariants by
\[
              Q_a-Q_0=-\tfrac12\sum_i(z_i-z_{i+a})^2 .
\]
This is an integral second Chern class. Push a line of class \(z_0-z_a\) forward from the splitting extension of degree \(t\). Its conjugates have sum zero and their pairwise products give the displayed expression by the elementary symmetric identity. This also handles the half-turn at two, with no division of a cycle. The list is empty if \(t=1\).

\subsection{The row obstruction}

\begin{lem}\label{rows}
For any \(C_t\)-module \(M_0\) free of finite rank over \(\Z\), write an element of \(I_n\otimes M_0\) as rows \((w_i)\) with sum zero in \(M_0\). The map
\[
 \frac{(I_n\otimes M_0)^\rho}{\cN_t(I_n\otimes M_0)}
 \ \xrightarrow{\ \sim\ }\
 \frac{\ker(\cN_t:M_0\to M_0)}{(\rho-1)M_0},
 \qquad (w_i)\longmapsto\left[\sum_O w_{i_O}\right]
\]
is an isomorphism, using one representative \(i_O\) per orbit of the positions. For \(M_0=I_n\) the right side is cyclic of order \(t\), generated from the invariant tensor
\begin{equation}\label{initial}
                     z_n=\sum_i e_i\otimes(e_{i+1}-e_i).
\end{equation}
The transpose of this tensor gives the negative generator.
\end{lem}

\begin{proof}
Invariance says \(w_{\rho i}=\rho w_i\). This makes the representative sum well defined modulo differences, with norm zero. Norms of zero-sum tensors give zero, since the sum modulo differences then counts each initial row once. Put a given norm-zero entry on one orbit and extend equivariantly, putting zero elsewhere, to obtain surjectivity. Conversely place the selected entries on just the representative rows of \(P_n\otimes M_0\). The norm of this tensor is the original invariant one. If the row sum is \((\rho-1)b_0\), subtract \((\rho-1)\) applied to a single row of entry \(b_0\). The norm is unchanged and the new tensor has row sum zero.

The right side is \(H^1(C_t,M_0)\) in the cyclic resolution. For \(M_0=I_n\) the augmentation sequence for \(P_n\) identifies it with \(\Z/t\), since invariant permutation vectors have augmentations exactly \(t\Z\) and \(H^1(C_t,P_n)=0\). The class of \((\rho-1)e_0\) is the connecting image of 1. In \eqref{initial} both sums vanish, and choosing representatives \(0,\ldots,g-1\) gives the telescoping sum \(e_g-e_0\). For the transpose it gives \(e_{-1}-e_{g-1}=-(\rho-1)e_{-1}\).
\end{proof}

For each unordered pair of distinct nonzero ends this leaves a candidate obstruction of order \(t\) from \(I_n\otimes I_n\). The tensor \eqref{initial} is fixed already over \(k\). So far we have proved an upper bound on the defect. The next section proves that unrestricted cycles cannot reduce it.

\section{A determinant test for arbitrary cycles}\label{detsec}

\begin{prop}\label{upstairs}
With \(t_j=n_j/\gcd(n_j,d)\), there is a \(\Gamma\)-equivariant isomorphism
\begin{equation}\label{wedge}
 \bigoplus_j\bigl(\bigwedge\nolimits^2 W_j\bigr)\otimes\Z/t_j
                       \ \simeq\ \mathcal B_d/\mathcal R_d .
\end{equation}
For \(u,v\in W_j\), insert \eqref{initial} in the two copies of \(I_{n_j}\) specified by \(u,v\) via \eqref{augmentation}, and multiply in \(\Sym^2 L_j\). This gives the image of \(u\wedge v\).
\end{prop}

\begin{proof}
Let a class in \(\mathcal B_d\) be represented by a cycle on \(U_d\). Subtract the directly descended classes of Section~\ref{cyclicsec}. What remains is a sum of terms \(I_n\otimes I_n\) on pairs of nonzero ends in single blocks. Fix one such pair and a translate of the marked subvariety on which exactly those two ends are active. Pass to \(Kk_d\). The subgroup acting on all positions is unchanged, since \((e,N)=1\) and
\(\gcd(\operatorname{lcm}(e,d),N)=\gcd(d,N)\).

Write \(X,S,T,P\) for the corresponding test varieties. Pull the cycle back to \(X\times S\) and then to the fibre \(F_z\times\bar S\), using the intersection-theoretic pullback between smooth varieties. Numerical equivalence is respected by the projection formula. Every other pair gives zero because one of its differences is from an inactive end. Ordering the selected pair with \(X\) first, its value on the fibre has mixed class
\begin{equation}\label{rows0}
               \sum_i h_i w_i,\qquad
          w_i\in I_n\subset M=N^1(\bar S),\qquad \sum_i w_i=0 .
\end{equation}
Indeed \(e_{i+1}-e_i\) maps to the difference \(h_{i+1}-h_i\) on the first side and to \(D'_i\) on the second. Any reversal of the chosen ordering only negates the obstruction.

\smallskip\noindent\emph{Coefficients of a perfect complex.}
For the cycle remaining after the subtractions take the integral linear combination of the structure sheaves of its components in \(K_0(U_d)\). These sheaves have finite locally free resolutions since the variety is smooth and projective. Its Chern character vanishes below codimension two and the degree-two term is the cycle rationally. For an integral component this follows by removing its singular locus, applying Riemann--Roch for a regular immersion on the remaining open and using Chow localization, since the removed set has ambient codimension at least three \cite[\S15]{Fulton}. The assertion extends additively. Derived pullback of this class thus gives the numerical calculation \eqref{rows0} through its character, even if the original cycle meets the test variety improperly.

Expand its restriction in the projective bundle basis \cite[\S8, Theorem 2.1]{Quillen} on \(F_z\times\bar S\) as
\[
      \sum_{0\le\nu_i<n} [\OO_{F_z}(-\nu)]\,E_\nu,\qquad
      E_\nu\in K_0(\bar S),\qquad c_\nu=c_1(E_\nu)\in M .
\]
Here \(\OO(-\nu)\) is the exterior product of the negative powers of the hyperplanes. The restriction is defined over \(Kk_d\). Uniqueness and the degree-two mixed part give
\begin{equation}\label{matrix}
      c_{\rho\nu}=\rho c_\nu,\qquad w_i=-\sum_\nu \nu_i c_\nu .
\end{equation}
For the first relation, the actual field generator induces a generator of the same cyclic action on the coefficient lattice and positions, so we can use \(\rho=\sigma^g\). For the second, test with a line on position \(i\), points in the other positions, and a curve of Lemma~\ref{testcurve}. The Chern character term on the product of the two curves has degree \(-\nu_i\deg_C(c_\nu)\) for this summand. The other terms of codimension two are pure on one side and have degree zero there. The test degrees separate \(M\), and its torsion-freeness makes the equality integral.

\smallskip\noindent\emph{A divisibility forced by the period.}
Write \(a_\nu=\sum_i\nu_i\). We claim
\begin{equation}\label{perioddiv}
                             a_\nu c_\nu\in nM .
\end{equation}
Pull the complex on \(\bar X\times\bar S\) further to
\[
               (\bar T\times_{\bar P}\bar X)\times\bar S .
\]
The extra copy of \(\bar T\) splits the Azumaya algebra, by its tautological ideal. Thus all factors of \(\bar X\) become projective bundles over \(\bar T\). For their relative hyperplanes take the genuine difference lines having fibre classes \(h_i-h_*\), with \(*\) the added factor. Each is a relative hyperplane up to tensoring by a line on the base. In the resulting negative-power basis let \(B_\nu\in K_0(\bar T\times\bar S)\) be the coefficients. Restrict to the fibre \(T_z\) over the origin, writing \(T_z\) here over \(\bark\). By uniqueness of the expansion,
\[
           B_\nu|_{T_z\times\bar S}
                    =[\OO_{T_z}(-a_\nu)]\boxtimes E_\nu .
\]
Indeed the negative-power basis itself adds \(+a_\nu\) on the extra factor.

Pull \(B_\nu\) back along a test curve \(C=\PP^1\to\bar S\). Use the basis \(1,[\OO_{\mathrm{point}}]\) for the \(\PP^1\)-factor of \(K_0(\bar T\times\PP^1)\). The second coefficient belongs to \(K_0(\bar T)\) and restricts on \(T_z\) to
\[
                    \deg_C(c_\nu)[\OO_{T_z}(-a_\nu)],
\]
since \(1\) and \([\OO_{\mathrm{point}}]=1-[\OO(-1)]\) have rank and degree vectors \((1,0)\) and \((0,1)\). Restriction of the coefficient is computed in \(K_0\) by derived pullback. Taking the determinant of a virtual difference uses the inverse determinant for the negative summand. Its determinant is an actual line bundle of fibre degree \(-a_\nu\deg_C(c_\nu)\). By Lemma~\ref{period} this degree is divisible by \(n\). The test curves generate all of \(M^\vee\), proving \eqref{perioddiv}. The divisibility was obtained from a line bundle and remains integral at the characteristic prime.

\smallskip\noindent\emph{From the determinant to the norm.}
For a \(\rho\)-orbit of multi-indices of length \(a\mid t\), fix \(\nu\) in the orbit and set
\[
       u_\nu=\sum_O\sum_{j'=0}^{a-1}\nu_{\rho^{j'}i_O}.
\]
Each position orbit repeats the pattern \(b=t/a\) times. Hence \(a_\nu=bu_\nu\). By \eqref{perioddiv} choose \(D_\nu\in M\) with \(a_\nu c_\nu=tD_\nu\), using only \(t\mid n\). Cancel \(b\) in the torsion-free lattice \(M\) to get \(u_\nu c_\nu=aD_\nu\). Put
\[
 Y_\nu=\sum_{i=0}^{a-1}\rho^iD_\nu,\qquad
 tY_\nu=\sum_{i=0}^{a-1} a_\nu\rho^i c_\nu .
\]
Modulo \((\rho-1)M\), the contribution of the orbit to the sum of the representative rows in \eqref{matrix} is \(-u_\nu c_\nu\), hence \(-Y_\nu\). Indeed all conjugate coefficients can be replaced by \(c_\nu\), and reversal of the cyclic order in the sum defining \(u_\nu\) has no effect. The sum of the right sides in the last display, over one representative of each multi-index orbit, is minus the sum of \emph{all} rows by \eqref{matrix}. It is zero by \eqref{rows0}. Therefore \(\sum_\nu Y_\nu=0\) in \(M\), since \(t>0\) and \(M\) is torsion-free. Both cancellations took place before passing to coinvariants. Projecting \(M=P_n\oplus I_n\) equivariantly to \(I_n\), the representative row sum vanishes modulo differences there. By Lemma~\ref{rows} the selected pair is a norm.

This argument tests every pair. Conversely all such norms descend by transfers of products. To make the identification intrinsic, use the bilinear construction in the proposition. Inserting \(u\) twice gives a descended class because it belongs to the symmetric square of one labelled copy of \(I_n\), for which the preceding Chern class argument applies by functoriality of the labels. Transposition negates the generator by Lemma~\ref{rows}. Thus the pairing is alternating, including at two. On the basis \(\delta_a-\delta_0\) the resulting exterior-square map is exactly the isomorphism just proved, and its definition is equivariant without a choice of reference end.
\end{proof}

\section{Arithmetic cohomology on the cover}\label{arithsec}

We compare arithmetic degree four with the numerical calculation on \(U\) before taking the quotient. For \(v\ne p\), the geometric groups in degrees three and four are respectively zero and free by \eqref{low}. Hochschild--Serre, using the cohomological dimension one of finite fields for torsion modules, gives
\[
        B_{v,d}(U)\simeq T_{v,d}(U).
\]
Indeed at finite length the geometric group in degree three vanishes by the coefficient sequence. Invariants commute with inverse limits. The arithmetic class restricts to the ordinary geometric one \cite[Remark 3.1]{Kahn}.

At \(p\), it is important to compute the logarithmic groups and to identify the image of the specified class map. A comparison after tensoring the final cokernel with \(\Q_p\) would lose precisely the information at issue.

\subsection{Logarithmic classes in low degrees}

\begin{lem}\label{log}
The geometric groups of the cover satisfy, for every \(s\ge1\),
\[
 H^1_{\et}(\barU,\nu_s(2))=0,\qquad
 H^2_{\et}(\barU,\nu_s(2))\simeq(\Sym^2 L)\otimes\Z/p^s .
\]
The second isomorphism uses products of logarithmic first Chern classes and respects the group actions and reduction in \(s\).
\end{lem}

\begin{proof}
Write \(B^a=d\Omega^{a-1}\), \(Z^a=\ker(d:\Omega^a\to\Omega^{a+1})\) for sheaves of forms, coherent under Frobenius pushforward. Their \'etale cohomology can be computed coherently. With the Frobenius twists of scalars understood, Cartier gives exact sequences
\begin{align*}
 0&\to\OO\xrightarrow{F}\OO\to B^1\to0,\\
 0&\to B^a\to Z^a\xrightarrow{C}\Omega^a\to0,\qquad
 0\to Z^a\to\Omega^a\to B^{a+1}\to0,\\
 0&\to\nu_1(2)\to Z^2\xrightarrow{1-C}\Omega^2\to0 .
\end{align*}
For the last line see Illusie \cite[0 \S\S2.1, 2.4 and I Lemma 5.7.3 with \(n=0\)]{Ill}. There the map is \(1-C^{-1}\) with target modulo exact forms. A closed \(z\) fixed by Cartier lies in its logarithmic kernel. Conversely logarithmic forms are closed and fixed. Given \(\omega\), choose \'etale locally \(\eta\) with \(\eta-C^{-1}\eta=-\omega\bmod B^2\). Then \(z=\eta+\omega\) is closed with \(Cz=\eta\). This proves the last surjectivity.

By the low-degree Hodge calculation, higher cohomology of \(\OO\) vanishes through degree four and Frobenius is bijective on constants. Hence \(H^i(B^1)=0\) for \(0\le i\le3\). Cartier on \(Z^1\) induces isomorphisms through degree two and an injection in degree three. Inclusion into \(\Omega^1\) also gives isomorphisms through degree two, since the spanning degree-one Chern cocycles \(d\log g_{\alpha\beta}\) are fixed by Cartier and the other groups vanish. In degree one, Cartier has already identified the dimensions up to scalar twist, so surjectivity of inclusion suffices. In degree three both groups vanish. Thus \(H^i(B^2)=0\) for \(i\le2\).

It follows that \(H^0(Z^2)=H^1(Z^2)=0\) and Cartier injects \(H^2(Z^2)\) into \(H^2(\Omega^2)\). The products of the labelled Chern cocycles are closed, fixed by Cartier and give a basis of the latter group. Thus in these coordinates \(1-C\) acts on cohomology by \(x\mapsto x-x^{1/p}\). The last exact sequence gives the two claims at length one.

For \(s\ge2\) use
\[
      0\longrightarrow\nu_{s-1}(2)\xrightarrow{p}\nu_s(2)
                    \longrightarrow\nu_1(2)\longrightarrow0 .
\]
These sequences also follow from the coefficient triangles using the single-sheaf description \cite[Theorems 8.3--8.4]{GL}, \cite[Theorem 2.6(b), Theorem A.5 and Corollary A.7]{Kahn} on the two sites at all lengths. On symbols the first map multiplies a lift by \(p\). The length-one products lift to the products of logarithmic Witt classes at every length. This kills the outgoing boundary in degree two. The vanishing in degree one propagates, giving a short exact sequence in degree two. Comparison with the corresponding sequence of free modules at lengths \(s-1,s,1\) proves the assertion by induction. Also \(H^0_{\et}(\barU,\nu_s(2))=0\) for all \(s\), by the vanishing for \(Z^2\) and the same short exact sequences.
\end{proof}

Consequently Hochschild--Serre at each length and passage to the inverse limit give
\begin{equation}\label{plog}
       B_{p,d}(U)\simeq
       \left(\varprojlim_s H^2_{\et}(\barU,\nu_s(2))\right)^{G_d}
       \simeq(\Sym^2 L)^{G_d}\otimes\Z_p .
\end{equation}
There is no assumption that taking invariants preserves surjectivity of reductions.

\subsection{Normalizing the image of the motivic cycle map}

\begin{lem}\label{normal}
Under \eqref{fixed} and \eqref{plog}, the image of arithmetic cycles on \(U_d\) at \(p\) is the numerical image tensored with \(\Z_p\). This holds compatibly for all \(d\). More precisely, in the product coordinates of Lemma~\ref{log}, the geometric motivic class of each \(z\in\CH^2(\barU)\) has vector \(u[z]_{\rm num}\) for a single \(u\in\Z_p^\times\) independent of \(z\) and \(d\). We do not assert that \(u=1\).
\end{lem}

\begin{proof}
Kahn \cite[Remark 3.1]{Kahn} asks about compatibility with the logarithmic class of Gros. Diaz \cite[(18)--(19) and the ensuing discussion]{Diaz} treats the logarithmic edge map. Annala and Elmanto \cite[Definition 4.18 and Remarks 4.19--4.20]{AE} identify their class with that of Gros and describe its crystalline realization. We give a direct check of the normalization needed here on individual cycles, using intersections of divisors on a flag bundle.

\smallskip\noindent\emph{Change of topology.}
Write \(c_s\) for the motivic cycle map modulo \(p^s\). For a smooth variety over a perfect field of characteristic \(p\), it is the composite
\[
 \CH^2(-)/p^s\simeq H^2_{\rm Zar}(-,\epsilon_*\nu_s(2))
      \longrightarrow H^2_{\et}(-,\nu_s(2)),
\]
where \(\epsilon\) is the change of sites. Indeed, integral Zariski motivic cohomology in degree five and weight two vanishes by the higher Chow description. The coefficient triangle thus gives the source. At every length the finite coefficient complexes on the two sites are concentrated in cohomological degree two, with the indicated sheaves there \cite[Theorems 8.3--8.4]{GL}, \cite[Theorems 2.6(b), A.5 and Corollary A.7]{Kahn}. After removing the shift, a map from a sheaf in degree zero to \(R\epsilon_*\nu_s(2)\) factors uniquely through its degree-zero truncation. On that sheaf the comparison is the identity, since both identifications use the same \(d\log\) symbols.

To check that \(c_s\) commutes with length reduction and smooth pullback, it suffices by Gersten injectivity \cite[Theorem A.3]{Kahn} to compare the maps on the sole cohomology sheaf at generic points of smooth opens. Reduction sends the symbol \(\{a,b\}\bmod p^{s+1}\) to \(\{a,b\}\bmod p^s\). Witt restriction preserves Teichm\"uller representatives and commutes with \(d\), so it sends \(d\log[a]\wedge d\log[b]\) to the same expression at length \(s\). For a smooth morphism use flat pullback on cycle complexes. Each source component dominates a target component by openness, and the symbol map commutes with the resulting field extensions. Passage to \(\bark\) follows by continuity over finite extensions.

\smallskip\noindent\emph{One unit for all products.}
Work over \(\bark\). On \(\PP^h\), \(h\ge2\), let \(x\) be the Chow hyperplane class and \(\lambda\) its logarithmic first Chern class at length \(s\). The target is cyclic of order \(p^s\) generated by \(\lambda^2\), by the finite-length projective bundle formula \cite[I, 2.1.11--2.1.17]{Gros}. The \(d\log\) transition cocycles and their product are defined on a Zariski trivializing cover. The map from \v{C}ech cohomology to sheaf cohomology respects products and change of sites, so \(\lambda^2\) lies in the image. No acyclicity of the cover is required. The source is cyclic of the same order, whence
\[
             c_s(x^2)=u_{h,s}\lambda^2,\qquad
             u_{h,s}\in(\Z/p^s)^\times .
\]

For a morphism \(f:Y\to\PP^h\) with \(Y\) smooth, the map
\(F(g,y)=gf(y)\) on \(\GL_{h+1}\times Y\) is smooth. Indeed \((F,\operatorname{pr}_Y)\) is smooth by locally lifting \(f\) along the orbit map with smooth parabolic stabilizer and absorbing the lift into \(g\). Linearization gives \(F^*\OO(1)\simeq\operatorname{pr}_Y^* f^*\OO(1)\). Apply smooth naturality to \(F\) and \(\operatorname{pr}_Y\), then restrict the resulting equality in logarithmic cohomology to the identity section. Only ordinary pullback of logarithmic forms is used in this last step. Thus the same formula holds for \(c_1(f^*\OO(1))^2\). Taking a linear plane shows \(u_{h,s}=u_{2,s}=:u_s\). Reduction of the plane formula from length \(s+1\) to \(s\) gives \(u_{s+1}\equiv u_s\bmod p^s\), since the reduced generator has order \(p^s\).

On \(\PP^h\times\PP^h\) expand \(c_s(x_1x_2)\) in the basis \(\lambda_1^2,\lambda_1\lambda_2,\lambda_2^2\). The same action argument with two linear groups permits substitution in both variables. Test on \(\PP^2\) with one component linear and the other constant, then reverse them. Both pure coefficients vanish. Two linear components give mixed coefficient \(u_s\). Using the maps given by two globally generated line bundles, padding their linear systems if necessary, we obtain
\begin{equation}\label{logprod}
       c_s(c_1(D)c_1(D'))=u_s\,c_{1,\log}(D)c_{1,\log}(D') .
\end{equation}
Differences of very ample bundles give all line bundles on a smooth projective variety. This argument applies at two without polarization.

\smallskip\noindent\emph{From an arbitrary cycle to divisors.}
Let \(Z\subset\barU\) be integral of codimension two, possibly singular. Use a finite locally free resolution to write \(\xi=[\OO_Z]=[E]-[F]\). In the integral Chow groups,
\[
                  c_1(\xi)=0,\qquad c_2(\xi)=-[Z].
\]
Indeed \(\xi\) vanishes off \(Z\). Localization gives the first assertion and places \(c_2(\xi)\) in \(\Z[Z]\). This subgroup is free of rank one since \(Z\) has positive degree for a very ample class. The rational leading-term calculation of Proposition~\ref{upstairs} gives \(\operatorname{ch}_2(\xi)=[Z]\), fixing the integer coefficient. Compare \cite[Example 15.3.6]{Fulton}. We apply this to one integral component at a time.

There is also a direct integral check. Remove the singular locus of \(Z\) from \(\barU\). The remaining immersion is regular of codimension two. The localized second Chern class of its structure sheaf gives \(-[Z_{\rm reg}]\) on the ambient fundamental class \cite[Tag 0FEH, part~(2)]{Stacks}. Pushing forward gives the ordinary second Chern class \cite[Tag 0FB0, equation~(42.50.2.1)]{Stacks}. The removed locus has codimension at least three in \(\barU\), so restriction on \(\CH^2\) is an isomorphism by localization. This proves the sign and coefficient also at two.

On the simultaneous complete flag bundle \(\rho:P\to\barU\), let \(L_i,M_j\) be the respective line subquotients of \(E,F\) after pullback. Their two determinant lines agree. Thus the cross terms in degree two of \(c(E)c(F)^{-1}\) cancel, and in \(\CH^2(P)\)
\[
 \rho^*[Z]=
 \sum_{j<j'}c_1(M_j)c_1(M_{j'})
       -\sum_{i<i'}c_1(L_i)c_1(L_{i'})=:R .
\]
For a specified polynomial \(B\) in first Chern classes of line bundles write \(B_{\log,h}\) for the expression obtained by replacing each factor with its logarithmic class at length \(h\). We need no assertion that this operation respects arbitrary Chow relations.

\smallskip\noindent\emph{A degree test at one length.}
Let \(B_\alpha\) be the basis monomials of \eqref{numlattice}, \(C_i\) the complementary tests there and \(T_{i\alpha}=\deg(C_i B_\alpha)\). Write \(v_h\) for the vector of \(c_h([Z])\) in Lemma~\ref{log} and \(m\) for the numerical vector of \(Z\). Smooth pullback along \(\rho\) and \eqref{logprod} give
\[
          \sum_\alpha v_{h,\alpha}(\rho^*B_\alpha)_{\log,h}
                              =u_h R_{\log,h}.
\]
To test this equality take the product \(\eta\) of the relative hyperplane classes of the successive projective bundles defining \(P\), each raised to that step's relative dimension and pulled up to \(P\). Then \(\rho_*\eta=1\) in Chow by the projective bundle formula.

On a smooth projective \(D\)-fold over \(\bark\), the logarithmic trace of a product of \(D\) divisor classes at length \(h\) is their intersection degree modulo \(p^h\). Use the finite-length maps of Gros \cite[II, Definition 1.2.8, Proposition 2.1.1, Corollary 2.2.5 and Proposition 2.5.1]{Gros}. Indeed, write each divisor as a difference of very ample divisors and use multilinearity. Take general members successively, so all the partial intersections are smooth of the expected dimensions. For each divisor inclusion \(i\), the class of the divisor is \(i_*1\). The projection formula restricts the remaining factors to it. Transitivity reduces the trace to the sum of the traces of the final reduced points, each one in \(\nu_h(0)(\bark)=\Z/p^h\). All products use the same logarithmic convention.

Multiply the displayed equality by \((\eta\,\rho^*C_i)_{\log,h}\) and take this trace on \(P\). In Chow, \(\deg(\eta\,\rho^*C_i\,R)=\deg(C_i[Z])\). Thus
\[
                         T v_h=u_h Tm\pmod{p^h}.
\]
Only divisors enter the logarithmic trace, even when \(Z\) is singular. In particular no comparison on a singular support has been assumed.

Put \(a=v_p(\det T)\), finite by \eqref{numlattice} and its proof. The adjugate gives a matrix \(Q\) over \(\Z_p\) with \(QT=p^a I\). For a desired length \(s\) take \(h=s+a\). Lift \(v_h,u_h\) to \(\Z_p\)-coordinates and multiply the congruence by \(Q\). The difference \(v_h-u_h m\) is then divisible by \(p^s\), since \(p^a(v_h-u_h m)\) lies in \(p^{s+a}\) times the free lattice. Cancellation takes place in this lattice. Reducing the motivic class, the product basis and the plane unit gives
\[
                            v_s=u_s m\pmod {p^s}.
\]
We used only the trace at length \(h\). The intersection matrix need not be invertible modulo \(p\).

Additivity and \(u=\varprojlim_s u_s\) give the claim on every geometric cycle. By \eqref{plog}, restriction detects arithmetic classes. The same unit therefore works over every \(k_d\), and multiplying a \(\Z_p\)-submodule by it preserves the image. After base change to \(\bark\), a finite extension of constants splits into sheets. Restriction keeps the vector and trace adds its conjugates. These formulas determine the arithmetic maps by injectivity of geometric restriction, even for extension degree divisible by \(p\).
\end{proof}

\section{Passing to the quotient away from the group order}\label{average}

Fix \(v\nmid|\Gamma|\), including \(v=p\), and let \(\Lambda=\Z_v\). Pullback along \eqref{cover} identifies the geometric numerical group of \(V\) over \(\Lambda\) with the \(\Gamma\)-invariants on \(\barU\). Indeed the two composites of pullback and pushforward are multiplication by the degree downstairs and the sum of the group operators upstairs. The same calculation identifies the images of cycles over \(k_d\) with the invariant images upstairs, by pushing forward an actual cycle and dividing by the unit \(|\Gamma|\). The actions of \(\Gamma\) and \(G_d\) commute.

The cohomological comparison is equally valid. For \'etale coefficients use finite \'etale descent, first at finite lengths for the logarithmic groups. Averaging is exact and commutes with the inverse limits. For crystalline cohomology use finite \'etale descent on the crystalline site. On divided-power thickenings the finite \'etale cover lifts uniquely and the trace and pullback have the same two composites. Equivalently one computes by its \'etale nerve, with the higher group cohomology contracting by averaging. This works at each Witt length and over the complete base, and commutes with \(\Phi\). For the cycle images, after pullback the class of the pushforward of an actual cycle is the sum of its translates by flat base change. This uses only compatibility with smooth pullback for the logarithmic map. At \(p\), in the coordinates identified by pullback, the formula of Lemma~\ref{normal} therefore holds for each class downstairs with the very same unit. Indeed flat pullback preserves the cycle representatives, and both pullbacks are injective by averaging. It follows in particular from Section~\ref{arithsec} that at the primes in question
\[
     \Delta_d(V)\otimes\Lambda\ \simeq\ D_{v,d}(V)\
           \simeq\ C_{v,d}(V)\
           \simeq\bigl(\Delta_d(U)\otimes\Lambda\bigr)^\Gamma .
\]
At \(p\) one can multiply the logarithmic vector by \(u^{-1}\) in these identifications to send each cycle to its numerical vector. This rescaling is uniform in \(d\) and commutes with both tower maps.

On the geometric coefficient side the same averaging realizes all classes by cycles. In crystalline cohomology over \(\W(\bark)\) the averages of the monomials generate the invariant module and each is the pullback of the corresponding transferred cycle divided by a unit.

It remains to remove mixed terms between blocks in the last group. Decompose \(\Sym^2 L\) into the within-block part and the \(L_i\otimes L_j\) for \(i<j\). By \eqref{augmentation} and the average splitting, transitivity gives
\[
                 (L_j\otimes\Lambda)^{\Gamma_j}=P_{n_j}\otimes\Lambda
\]
via the average of all end inclusions. In fact the invariant part of \(W_j\otimes\Lambda\) is zero. The groups act independently, so the invariant mixed part is a tensor product of permutation lattices over \(\Lambda\). Its Frobenius invariants are sums over orbits of pairs of positions. Each sum descends over \(k_d\) on \(U\) by transferring a product of the two averaged labels from its stabilizer field, clearing only denominators \(r_i r_j\) invertible in \(\Lambda\).

Thus every invariant target class can have all its mixed components subtracted by an invariant descended class. The remaining relations are exactly the intersection \(\mathcal R_d\) from Proposition~\ref{upstairs} after flat extension and taking \(\Gamma\)-invariants. Here taking the invariants is exact, so no projection of arbitrary descended classes was used. Lemma~\ref{edge} gives
\begin{equation}\label{good}
 \Delta_d(V)\otimes\Lambda\simeq
 \bigoplus_j\left(\bigwedge\nolimits^2 W_j\otimes\Z/t_j
                     \otimes\Lambda\right)^{\Gamma_j}
        \simeq \bigoplus_j(\Z/t_j)\otimes\Lambda .
\end{equation}
The generators are the reductions of the same oriented sums \(\omega_j\) at every level.

\section{The primes dividing the group order}\label{aux}

Let \(v\mid|\Gamma|\). Then \(v\) is odd and prime to \(pN\). Here the geometric quotient can have \(v\)-torsion. We must account for this torsion before making a statement about the full cycle cokernel.

Let \(H\subset\Gamma\) be a Sylow \(v\)-subgroup, cyclic of order \(m'=v^a\), and put \(B=U/H\). The map \(B\to V\) is finite \'etale of degree prime to \(v\). It suffices to prove generation on \(B\), then transfer. Likewise for fixed-field surjectivity we may first pass from \(k_d\) to \(k'=k_d k_N\), whose degree over \(k_d\) divides \(N\). Transfer back divides out only a unit in \(\Lambda=\Z_v\). We will prove
\begin{equation}\label{auxgoal}
 H^3_{\et}(\bar B,\Lambda(2))=0,\qquad
 \CH^2(B_{k'})\otimes\Lambda\twoheadrightarrow
           H^4_{\et}(\bar B,\Lambda(2))^{\Gal(\bark/k')}.
\end{equation}

\subsection{The integral filtration}

Use the basis of \(L\) consisting in each block of \(h_j\) and the labels on the first \(n_j-1\) positions of each end. The action of \(H\) permutes this basis with free or fixed orbits. Every fixed basis line has a linearization over \(k'\). For \(h_j\) use permutation of the ambient tensor spaces. For a fixed end use the tautological linearization on the position in that end. Thus the fixed lines descend to \(B_{k'}\).

Consider the Cartan--Leray sequence on geometric constants
\begin{equation}\label{CL}
 E_2^{u,w}=H^u\bigl(H,H^w_{\et}(\barU,\Lambda(2))\bigr)
              \Longrightarrow H^{u+w}_{\et}(\bar B,\Lambda(2)).
\end{equation}
We use its products with the twists distributed between the factors. One construction takes the finite \'etale nerve and the derived inverse limit of the finite-coefficient complexes. Finite-level cohomology is finite. For group cohomology the cyclic resolution is finite free in each degree, and each total degree of the first-quadrant calculation uses finitely many terms. Thus one obtains the integral spectral sequence, or equivalently the derived invariants of the integral coefficient complex. Filter the nerve by simplicial degree. At finite length the face maps and the Alexander--Whitney cup product commute with reduction and Frobenius. In each total degree this is a finite filtration of finite groups, so taking inverse limits preserves its successive exact sequences and the products.

Free orbits give no positive group cohomology. For a rank-one trivial \(\Lambda\)-module the periodic resolution, alternating the generator minus one and the norm, gives zero odd cohomology and \(\Lambda/m'\) in positive even degrees. Tate twists are trivial on \(H\) but must be retained under Frobenius. From \eqref{low} the whole total degree three vanishes. The only possible terms in total degree four are
\begin{equation}\label{pieces}
 \begin{array}{ll}
 (0,4)&(\Sym^2 L\otimes\Lambda)^H,\\
 (2,2)&H^2(H,L\otimes\Lambda(1)),\\
 (4,0)&H^4(H,\Lambda(2)).
 \end{array}
\end{equation}
They all survive. Incoming maps are from total degree three. Every possible outgoing target of total degree five below row four vanishes by the odd rows or the odd group degrees just computed. No control of \(H^5(\barU)\) is needed.

The first graded piece is the image of restriction to \(\barU\). It has basis the orbit sums of unordered pairs, allowing repetition, in the chosen permutation basis. A stabilizer cannot interchange two distinct entries since \(H\) has odd order. For a fixed pair the corresponding lines descend and give the product. For a nonfixed pair the orbit is free and we push the product from \(U\) to \(B\). All these cycles are defined over \(k'\), and subtracting them removes the first graded piece.

\subsection{The torsion classes and their fields of definition}

Over \(\bark\) use a faithful character of \(H\) and let \(c\in H^2_{\et}(\bar B,\Lambda(1))\) be the first Chern class of the associated line. It pulls back to zero upstairs. Its class in group degree two is a generator of \(H^2(H,\Lambda(1))\simeq\Lambda/m'\) after a choice of roots. To see the integral normalization, choose a generator of \(H\), a primitive \(m'\)-th root \(\zeta\) as its value, and compatible \(v^u\)-th roots \(\eta_u\) of \(\zeta\). In the Kummer boundary lift the character at exponent \(i\), \(0\le i<m'\), by \(\eta_u^i\). On adding \(i,j\) the coboundary is one unless there is a carry, when it is \(\eta_u^{m'}\), a primitive \(v^u\)-th root. This is the carry cocycle representing a generator in \(\mu_{v^u}/m'\mu_{v^u}\) for \(u\ge a\), in additive module notation. The cocycles are compatible. The inverse convention for associated bundles changes only the sign. In the periodic resolution the degree-two generator implements the shift by two, so its cup square generates \(H^4(H,\Lambda(2))\).

By multiplicativity the products of \(c\) with the fixed descended basis lines generate the middle graded piece in \eqref{pieces}, and \(c^2\) generates the last one. These are classes of cycles killed by \(m'\), with leading terms of order \(m'\). This proves geometric generation of the entire group, including the filtered torsion.

We still have to reach the invariant part by cycles over \(k'\). A square of a character class can be invariant without its character being defined there. Put \(Q'=\#k'\). Arithmetic Frobenius acts on \(c\) by \(Q'\), since raising character values to the \(Q'\)-th power tensors the associated line that many times. On a cyclic graded summand as above it acts by \((Q')^j\), where \(j=1\) for \(c\) times a fixed line and \(j=2\) for \(c^2\). The fixed subgroup is generated by \(v^{a-b'}\) times the chosen generator, with
\[
              b'=\min\{a,\operatorname{ord}_v((Q')^j-1)\}.
\]
If \(b'=0\) there is no contribution. Otherwise let \(f\) be the order of \(Q'\) modulo \(v^a\). The character is defined over the extension of degree \(f\). One has
\begin{equation}\label{valuation}
 \operatorname{ord}_v(f)=a-b',\qquad
 \operatorname{ord}_v\left(\sum_{i=0}^{f-1}(Q')^{ji}\right)=a-b'.
\end{equation}
Indeed the order modulo \(v\) divides \(j\), and \(v\) is odd, so \(v\nmid j\). For \(u\equiv1\bmod v\) the binomial formula gives
\(\operatorname{ord}_v(u^h-1)=\operatorname{ord}_v(u-1)+\operatorname{ord}_v(h)\):
a power prime to \(v\) preserves the valuation and a \(v\)-th power increases it by one. Apply this first after taking the order modulo \(v\), then with \(u=(Q')^j\). This gives \eqref{valuation}.

Transfer from the character field now realizes a generator of every invariant cyclic graded summand. Starting with an invariant class, subtract its first graded value as above, then the middle values, and finally the last one. Every remainder is invariant. This proves \eqref{auxgoal} without exactness of Frobenius invariants on a filtered torsion group.

\subsection{Arithmetic and numerical consequences}

Although integral geometric \(H^3\) vanishes, its finite-coefficient versions in general do not. They identify by the coefficient sequence with the \(v^s\)-torsion in geometric integral \(H^4\), with transition maps given by multiplication by \(v\). The latter torsion has bounded exponent by \eqref{pieces}. This inverse system is therefore pro-zero, meaning that the map to each fixed term vanishes from every sufficiently high level. The same is true after \(H^1\) of the field. Taking limits of the finite Hochschild--Serre exact sequences identifies arithmetic degree four with the fixed geometric group. The same conclusions hold on \(V\) by pullback and trace of degree prime to \(v\), first for geometric \(H^3\) and then for the cycle images. This proves \(C_{v,d}(V)=D_{v,d}(V)=0\) for these primes.

For the numerical assertion pull a class in \(N^2(\bar B)\otimes\Lambda\) back to \(N^2(\barU)\otimes\Lambda\). Its image lies in the first term of \eqref{pieces} by \eqref{numlattice}. The orbit sums already constructed over \(k'\) realize that image. Numerical pullback is injective even for this degree \(m'\), since pushforward composed with pullback is multiplication by \(m'\) on a torsion-free module. Hence those cycles realize the original class. Transferring from \(B\) to \(V\) and from \(k'\) to \(k_d\), both of degree prime to \(v\), proves
\(\Delta_d(V)\otimes\Lambda=0\).

\section{Integral generators over the whole tower}\label{tower}

The numerical group downstairs embeds by pullback in the finite-rank free group \eqref{numlattice}. Its integral invariants commute with flat extension of scalars. The numerical cokernel at any level is finite. Indeed one can transfer representatives of a basis of invariant numerical classes from finite fields of definition to obtain nonzero multiples in the image. Thus \eqref{good} together with Section~\ref{aux} determines the entire numerical group in \eqref{numclaim}. In particular there is no missing primary part supported at an auxiliary prime.

We construct generators before passing to primary components. Expand \(\omega_j\) in the wedge basis of differences \(\delta_a-\delta_0\), using any fixed order on the nonzero ends. For each basis wedge use \eqref{initial} and the corresponding two homomorphisms \(I_{n_j}\to\Pic(\barU)\), then multiply in Chow. Denote the resulting sum by \(z_j'\in\CH^2(\barU)\). It is fixed by \(G_1\), because \eqref{initial} is fixed as a tensor and the homomorphisms are equivariant. Its numerical image gives \(\omega_j\) in \eqref{wedge} at every level.

For \(t_j=n_j/\gcd(n_j,d)\), the class \(t_j z'_j\) descends in Chow at level \(d\). In fact the analogous multiple of each tensor is a norm in \(I_{n_j}\otimes I_{n_j}\) by Lemma~\ref{rows}. The labelled line bundles realizing the tensor preimage are defined over \(k_d k_{n_j}\). Take their products over \(k_d k_{n_j}\) and transfer to \(k_d\). Flat base change to \(\bark\) gives the sum of the \(t_j\) conjugates of the chosen preimage, hence \(t_j z'_j\) in Chow itself. Only this block's splitting field is used, so no additional factor from another block enters the norm.

Choose an integer \(u_0\) with \(u_0|\Gamma|\equiv1\bmod N\), and put
\[
                   z_j=u_0\pi_* z'_j\in\CH^2(\barV)^{G_1}.
\]
Its pullback is \(u_0\sum_{\gamma\in\Gamma}\gamma z'_j\). In \eqref{wedge} the numerical image of this expression is \(\omega_j\), since that class is invariant and \(t_j\mid N\). This needs no invariance of the chosen Chow lift under the end group. By \eqref{good} the \(z_j\) give the full direct sum of numerical generators, of exact orders \(t_j\) at level \(d\). Since \(t_j z_j\) descends even in Chow, the same classes define a section
\begin{equation}\label{sectionChow}
 A/A[d]\ \longrightarrow\
 \mathcal D_d:=\CH^2(\barV)^{G_d}/\im\CH^2(V_d)
             \ \longrightarrow\ \Delta_d(V),
\end{equation}
whose composite is the chosen isomorphism. Indeed on \(\Z/n_j\) the quotient by \(d\)-torsion is the reduction to \(\Z/t_j\).

For \(d\mid e\) these same geometric representatives give the restriction quotient. Transfer is the sum over the cosets of \(G_e\) in \(G_d\), so on them it is multiplication by \(e/d\). These maps are well defined since \((e/d)A[e]\subset A[d]\). The identical calculation applies to the cycle cokernels in \eqref{targets} and \eqref{arith}. At the good primes they have been identified using the actual image upstairs. At \(p\) one uses the Witt extension and trace on the crystalline classes, and the logarithmic restriction and trace on the products in Lemma~\ref{log}. A common unit in Lemma~\ref{normal} does not affect the maps. The auxiliary prime cokernels are zero. The arithmetic restriction on coefficient cohomology identifies \(B_{v,d}(V)\) with the invariants of the geometric inverse-limit coefficient group at all primes.

There is a useful formal check on these maps. For the numerical defect with base group \(A\), or for a single coefficient prime with \(A\) replaced throughout by its primary part, the composite of restriction from level one to level \(d\) and transfer back is multiplication by \(d\). The restriction kernel is therefore contained in \(A[d]\). Once the target order \(|A/A[d]|\) is known, counting forces equality and surjectivity. Transitivity and the same trace identity force both maps on all levels. The explicit representatives above serve the further purpose of lifting these maps to Chow classes modulo descent.

\section{Unramified lifts}\label{unram}

Put \(E_d=H^4_{\et}(V_d,\Z(2))\) with integral \'etale motivic coefficients. Write \(\bar E\) and \(\bar{\cH}\) for the corresponding geometric groups. We distinguish two applications of Colliot-Th\'el\`ene--Kahn.

First, Theorem 2.2 of \cite{CTK} identifies the quotient of \(\cH_{v,d}\) by its maximal divisible subgroup with the torsion of the arithmetic cycle cokernel. The finite-field smooth projective clause applies at \(p\). The cokernels computed above are finite, so this proves the remaining isomorphism in \eqref{cohclaim}. To record its map, the fundamental sequences \cite[(1.5), (2.4)--(2.6)]{CTK} give
\begin{equation}\label{Kahnseq}
 0\longrightarrow\CH^2(V_d)\longrightarrow E_d
                 \longrightarrow\cH_d\longrightarrow0
 \qquad\text{and}\qquad
 E_d\longrightarrow B_{v,d}(V).
\end{equation}
More explicitly, the composite \(E_d\to B_{v,d}(V)\to C_{v,d}(V)\) kills \(\CH^2(V_d)\). On the \(v\)-primary part the induced map from \(\cH_d\) is the reduced-quotient map just cited. This is the lift-and-realize description in the proof of \cite[Theorem 2.2]{CTK}.

Second, the restriction map
\begin{equation}\label{motivic}
                          E_d\ \xrightarrow{\ \sim\ }\ \bar E^{G_d}
\end{equation}
is an isomorphism here. By the proof of \cite[Theorem 6.3]{CTK} it is onto with kernel \(H^1(G_d,H^3_{\et}(\barV,\Z(2)))\). Proposition 6.7 there identifies this kernel with \(H^1(G_d,M)\) for
\[
                         M=\bigoplus_v H^3_{\et}(\barV,\Z_v(2))\{v\},
\]
where the braces denote the \(v\)-primary torsion and integral coefficient groups are inverse limits. The sum includes \(v=p\) by the convention in \cite[(1.1) and Proposition 6.7]{CTK}, using the limit of logarithmic \(H^1\) in degree three. These geometric degree-three groups vanish. Away from \(|\Gamma|\) this follows on the cover from \eqref{low} or Lemma~\ref{log}, then by trace. At the other primes it follows from \eqref{auxgoal} and the prime-to-\(v\) transfer. This uses no vanishing assertion for the integral \emph{motivic} group in degree three.

Applying \eqref{Kahnseq} before and after geometric extension yields an injection on Chow restriction and an isomorphism
\begin{equation}\label{kernel}
                   \mathcal D_d\simeq\ker(\cH_d\longrightarrow\bar{\cH}).
\end{equation}
Explicitly take an invariant geometric Chow class, lift its motivic image uniquely by \eqref{motivic}, and take the image of the lift in \(\cH_d\). Conversely a motivic lift of a class in this kernel restricts to an invariant geometric Chow class by exactness and injectivity of the geometric Chow map. This also gives the relevant portion of \cite[Corollary 6.9(a)]{CTK}.

The maps just used respect restriction and finite-field transfer, including at \(p\). Here is a check of the latter assertion. For a finite \'etale extension of constants, proper pushforward on global Bloch complexes commutes with the maps to \'etale hypercohomology. On \'etale opens this follows term by term by flat base change on cycles meeting all faces properly. Finite \'etale direct image is exact. The induced morphism of finite coefficient sheaves is trace, as may be checked after \'etale local splitting, where the map adds the sheets. This argument is on complexes and sheaves and does not require injectivity on cohomology after a splitting extension.

To identify the transfer on unramified groups, restrict to the function fields. The map in \eqref{Kahnseq} there is induced by the rational coefficient triangle \cite[Corollary 2.8 and Proposition 2.9]{Kahn}, which gives
\[
 H^4_{\et}(F,\Z(2))\simeq H^3_{\et}(F,\Q/\Z(2))
\]
for a field \(F\). Indeed rational \'etale motivic cohomology agrees with rational motivic cohomology, which vanishes for a field in weight two and degrees three and four. The triangle commutes with finite \'etale trace, which induces field corestriction. Unramified sections inject into the generic group by Gersten, at \(p\) using \cite[Theorem 4.1, \(q=1,\ i=2\)]{Shiho} and filtered colimits, and away from \(p\) as in \cite[\S1.1]{CTK}. Thus the asserted maps agree with the usual unramified transfers. In \eqref{motivic} they act on geometric lifts by summing conjugates. No division by the field degree is used.

Finally let \(\iota_d\) be the composite of the section in \eqref{sectionChow} and the map in \eqref{kernel}. To identify its image modulo the divisible subgroup, realize a unique motivic lift in \(B_{v,d}(V)\). Its geometric restriction is the geometric coefficient class of the original Chow representative, by functoriality of the realization. Arithmetic restriction identifies the coefficient target with the geometric invariants. Thus the generators \(z_j\) give exactly the numerical coordinates computed in Section~\ref{tower}, up to the single unit at \(p\), and there is no cokernel at the auxiliary primes. The resulting map to \(\bigoplus_v C_{v,d}(V)\) is an isomorphism on the finite summand. Since the maximal divisible subgroup is the kernel of the reduced-quotient map, this proves the splitting in Theorem~\ref{main} and its compatibility with the two kinds of maps. Its image is killed after adjoining \(k_N\), by the Chow norm calculation. This does not imply that the whole unramified group vanishes there.

For clarity, on the chosen summands transfer is already forced by restriction. For \(d\mid e\) and \(y\in A/A[e]\) choose a lift \(x\in A/A[d]\). The section respects restriction by construction and uniqueness of the motivic lift. Therefore
\[
 \operatorname{cor}_{e/d}\iota_e(y)
 =\operatorname{cor}_{e/d}\operatorname{res}_{e/d}\iota_d(x)
 =(e/d)\iota_d(x).
\]
The choice is immaterial since \((e/d)A[e]\subseteq A[d]\). The middle identity follows at the generic point for the finite separable extension of degree \(e/d\), using geometric integrality.

\begin{samepage}
For \(A=0\) take \(V=\PP^2_k\). The projective bundle formula and the vanishing of geometric degree three, with Lemma~\ref{log}'s calculation on projective space at \(p\), give all the cycle surjections. The reduced unramified quotient is zero by the same theorem of Colliot-Th\'el\`ene--Kahn, and the sections are zero. This completes the proof.
\par\end{samepage}

\clearpage
\section*{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex using GPT-6.3 Astra developed the constructions and proofs, wrote and typeset the paper. Separate Codex sessions checked descent and unramified lifts.\par
\smallskip\noindent Anthropic Claude Fable studied tori, lattices and projective approximations. Claude Opus explored cycle maps and the splitting principle. Some early Fable reviews were incomplete. Claude Fable 5.2 tested precision and tower generators. Google Gemini 4 Neon examined markings, normalization and splitting. Codex clarified basis descent and developed the degree test on the flag bundle. Fable 5.2 and Gemini 4 Neon independently tested the revised marking argument and Lemma 10 using anonymous excerpts. Codex then clarified length reduction and the integral Chern class calculation. Lean with Mathlib checked conditional algebra for field maps, determinants and precision. The geometry remains unformalized.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup

\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}